\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor}
\definecolor{ink}{RGB}{19,63,85}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\dd}{\operatorname{disc}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\e}{\mathrm e}
\newcommand{\pp}{\mathfrak p}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\num}{num}

\allowdisplaybreaks
\hypersetup{pdfauthor={Sultan Zhanakhmetov},pdftitle={Square divisibility and small factors of even Bernoulli polynomials}}

\title{\color{ink}\LARGE\bfseries Square divisibility and small factors\\[2pt] of even Bernoulli polynomials}
\author{Sultan Zhanakhmetov}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $F$ be a primitive integral factor of the even Bernoulli polynomial $B_N(X)$, with degree $d$ and positive leading coefficient $C$. We prove that both $F(0)^2$ and $F(1)^2$ divide the reduced numerator of $B_N/N$ whenever $N\ge200$ and $d^2\log(4N)+2d\log C<(N/2)\log 3$. The proof uses a length inequality in a truncated local algebra and a gap bound for Bernoulli coefficients modulo a prime. We also give a lower bound for factor degrees under a uniform zero bound for Dedekind zeta functions. Combining the two results with a separate large-factor estimate, we obtain a necessary condition for reducibility. With that estimate and the critical-line condition for the relevant Dedekind zeta functions, reducibility at a sufficiently large index forces a square divisor of the numerator of size at least $\exp(cN^{1/4})$ for some absolute $c>0$.
\end{abstract}
\noindent\small\textbf{2020 Mathematics Subject Classification.} 11B68, 11R09, 11R42.\\
\textbf{Keywords.} Bernoulli polynomials, Newton polygons, irregular pairs, prime ideals.
\normalsize
\section{Introduction}
Write
\[
 \frac{ze^{Xz}}{e^z-1}=\sum_{n\ge0}B_n(X)\frac{z^n}{n!},\quad
 B_n=B_n(0),\quad M_N=|\num(B_N/N)|.
\]
Here $N$ is positive and even, and the numerator is taken in lowest terms. Put $S(M)=\prod_p p^{\lfloor v_p(M)/2\rfloor}$ for $M\ge1$. Thus $S(M)^2$ is the largest square dividing $M$. All logarithms are natural.

The question whether every even Bernoulli polynomial is irreducible over $\Q$ has a long history \cite{Car,Bri}. Kimura \cite{Kim} studied the degrees of irreducible factors, and Adelberg \cite{Ad} treated higher order Bernoulli polynomials by local methods. For the Newton polygon at two see also Patel and Siksek \cite{PS}. Our approach starts with the values of a putative factor at the two points interchanged by $X\mapsto1-X$. Let $D_N$ be the least positive integer clearing the coefficients of $B_N(X)$. Evaluation of the integral factorization of $D_N B_N(X)$ at zero gives a divisor of $D_N B_N$. Two difficulties arise in trying to obtain a square divisor of $M_N$. The denominator of the polynomial can introduce primes absent from $M_N$, and the two values of a factor can coincide. The following theorem handles both issues.
\begin{thm}[Square divisibility]\label{square}
Let $N\ge200$ be even and let $F\in\Z[X]$ be primitive, of degree $d>0$ and leading coefficient $C>0$, dividing $B_N(X)$ over $\Q$. Suppose
\begin{equation}\label{size}
 J=d^2\log(4N)+2d\log C < (N/2)\log 3 .
\end{equation}
Then
\[
 \operatorname{lcm}(|F(0)|,|F(1)|)\mid S(M_N),
 \qquad \min(|F(0)|,|F(1)|)>C(N/100)^d.
\]
\end{thm}
The two square divisibilities are separate. The theorem applies to reducible $F$ as well. Its proof is finite and uses no hypothesis on zeros. The high order of contact of $B_N(X)$ and $B_N(-X)$ at zero forces a restriction on the total valuation selected from an initial group of roots. To isolate that group we locate a vertex of the Newton polygon using a short Pad\'e argument or a single base-$p$ borrow. The remaining descending edges are excluded by a resultant estimate.

Our second result uses a different part of the local factorization. For a number field $K$ and fixed $0<\delta\le1/2$, let $H_\delta(K)$ mean that every nontrivial zero of $\zeta_K$ has real part at most $1-\delta$.\footnote{For $\delta=1/2$ this is the extended Riemann hypothesis for $K$. On 12 December 2026 OpenAI released a manuscript and a Lean formalization covering Dedekind zeta functions of number fields \cite{OA}. Rubinstein reports an independent check of the formalization \cite{Rub}. We retain the explicit zero condition to identify the analytic input to the proof.}
\begin{thm}[Degree bound]\label{degree}
Let $F$ be an irreducible rational factor of $B_N(X)$, $d=\deg F$ and $K=\Q(\alpha)$ for a root $\alpha$ of $F$. Under $H_\delta(K)$, uniformly for sufficiently large even $N$,
\[
 d\gg_\delta N^{\delta/2}/\log N.
\]
\end{thm}
We exhibit a set of primes near $\sqrt N$ at which every small factor splits modulo $p$, possibly with repeated roots. Counting the simple roots and estimating the loss by a discriminant gives a lower bound for a prime ideal sum. The upper bound follows from the smooth explicit formula in Breuillard and Varj\'u \cite[Theorem 10]{BV}. This use of prime ideals is related to the author's density-one argument \cite{density}. Here the comparison is made at each index.

\begin{cor}\label{combined}
Assume that whenever $B_N$ is reducible for sufficiently large even $N$, it has an irreducible factor of degree $d$ satisfying
\begin{equation}\label{upper}
 d\ll \sqrt N\,\log\log N/\log N.
\end{equation}
Assume $H_\delta(K)$ for the corresponding root fields. Then at every such reducible index,
\[
 \log S(M_N)\gg_\delta N^{\delta/2}.
\]
In particular the extended Riemann hypothesis for these fields gives the exponent $1/4$.
\end{cor}
The upper bound \eqref{upper} is supplied by \cite[Theorem 1]{large}, taken as a separate input. Theorems~\ref{square} and~\ref{degree} do not depend on that manuscript. Section~\ref{filter} refines the obstruction using a local splitting test. The theory of higher irregular pairs \cite{Kellner} explains the frequency of this test along a fixed nonsingular branch. No upper bound for $S(M_N)$ at all indices is asserted.

\section{Local algebra and the resultant}
Throughout the proof of Theorem~\ref{square} let $D=D_N$, $M=M_N$, and normalize $v_p(p)=1$. We use von Staudt--Clausen, the Kummer congruences and the Newton polygon theorem in their usual forms \cite{IR,Was,Neukirch}. We work at zero. The polynomial $(-1)^dF(1-X)$ is primitive with the same leading coefficient, and $B_N(1-X)=B_N(X)$ gives the result at one.

Put $G=DB_N(X)$, $m=N-1$, and $P^-(X)=P(-X)$. We have
\[
 G^--G=DNX^m,\qquad
 0<|\Res(F,F^-)|\le C^{2d}(4N)^{d^2}=e^J.
\]
Indeed $B_N(-X)=B_N(1+X)$ and $B_N(1+X)-B_N(X)=NX^{N-1}$. Thus opposite roots would imply $B_N(0)=0$. All roots have modulus at most $2N$ by $|B_j|\le j!$ and the geometric series bound on the lower terms divided by $X^N$.

By minimality of $D$ and von Staudt--Clausen, $G$ is primitive and $D$ squarefree. By Gauss' lemma $F$ divides $G$ in $\Z[X]$, so $C\mid D$. For a prime $p$ put $a=v_p(N)$, $\epsilon=v_p(D)$. The monic polynomial $A$ of any Galois-stable selection of positive-valuation roots of $F$ over $\Q_p$ divides $F$ in $\Z_p[X]$ by monic division. Thus
\begin{equation}\label{budget}
 v_p(\Res(A,A^-))\log p\le J .
\end{equation}
When all positive-valuation roots are selected, $v_p(F(0))=v_p(A(0))$. In fact each remaining root $x$ has $v_p(x)\le0$, so the quotient $F/A$ divided by its constant term is a product of $1-X/x$ with integral coefficients. Its constant term is a unit by primitivity. The same reasoning applies to $G$.

\subsection{A bound for an initial group of roots}
If $p-1\mid N$, then $G(0)$ is a unit and the assertion follows by Gauss' lemma. Otherwise $p\ge5$ and $s=N\bmod(p-1)$ lies in $[2,p-3]$. By the Kummer congruences for divided Bernoulli numbers (the Euler factors are $1$ modulo $p$),
\[
 b=v_p(B_N/N)\ge0,\qquad B_N/N\equiv B_s/s\pmod p .
\]
Write $c_j=\binom Nj B_{N-j}$. Suppose an initial group of positive-valuation roots of $B_N$ ends at a vertex $(l,a)$ with $l>0$, all remaining valuations strictly smaller. The total valuation of this group is $b$. Suppose also that $F$ takes no positive-valuation roots outside this group. Factor
\[
 G=A U L
\]
where $A$ consists of the positive-valuation roots of $F$, $U$ of the rest of the initial group, both monic, and $L\in\Z_p[X]$. Put $t=v_p(A(0))$ and $k=\deg A$. Then $v_p(U(0))=b-t$. For each root $x$ of $A$, the strict separation gives $v_p(L(-x))=v_p(L(0))=a+\epsilon$.

\begin{lem}\label{length}
Under these assumptions $2t\le b$.
\end{lem}
\begin{proof}
Take $k>0$ and $R=\Z_p[X]/(A)$ with $x$ the class of $X$. Multiplication by $x^m$ has determinant of valuation $mt$, so $S=R/x^mR$ has length $mt$ over $\Z_p$. In $S$ we have $A^-U^-L^-=0$ by the difference identity.
The filtration $S\supseteq A^-S\supseteq A^-U^-S\supseteq0$ has successive quotients which are images of the cokernels of multiplication by $A^-,U^-,L^-$, respectively. Consequently
\[
 mt\le v_p(\Res(A,A^-))+m(b-t)+k(a+\epsilon).
\]
Indeed the first and last cokernels on $S$ are quotients of the corresponding cokernels on $R$, whose lengths are the valuations of the multiplication determinants. The middle one is a quotient of $\Z_p[X]/(X^m,U^-)$ of length $m(b-t)$ by triangularity.

If $a+\epsilon>0$ then $p\le N+1$ and $(a+\epsilon)\log p\le2\log(N+1)$. Since $d<\sqrt N$,
\[
 J+k(a+\epsilon)\log p < (N/2)\log3 +2\sqrt N\log(N+1)<(N-1)\log5
\]
for $N\ge200$ (divide by $N$ and use monotonicity). Thus $m(2t-b)\log p<m\log p$. Since $2t-b$ is integral, the assertion follows.
\end{proof}
If $a=\epsilon=0$, use all positive roots when $b>0$. If also $b=0$, there are none. It remains to isolate the required vertex for $a+\epsilon>0$.

\section{Locating the vertex before the last drop}
Assume $a+\epsilon>0$. Let $j$ be the first positive index with $v_p(c_j)=a-1$. When $a=0$, $\epsilon=1$ guarantees existence. When $a>0$, $j=s$. Indeed
\[
 c_i=(N/i)\binom{N-1}{i-1}B_{N-i},
\]
and for $1\le i\le s$ the binomial is a unit, with Bernoulli denominator divisible by $p$ first at $s$. All $0<i<j$ have ordinate at least $a$.
\begin{lem}
If $b>0$ there exists $0<i<j/2$ with $v_p(c_i)=a$.
\end{lem}
\begin{proof}
First suppose $a>0$ or $u=N\bmod p\ge s$. In the latter case $a=0$ and Lucas gives $j=s$ since $N>s$ and $\binom Ns$ is a unit. (If $N=s$, then $a=\epsilon=0$.) We claim there is an even $h$ with $s/2<h<s$ and $B_h\not\equiv0\pmod p$.

Otherwise, since $B_s\equiv0\pmod p$, the reduction of the rational series $T(z)=z/(e^z-1)$ through degree $s$ equals its truncation $Q(z)$ of degree $\le w=s/2$ modulo $p$. Here $s\ge6$ since $B_2$ is a unit and $s=4$ requires $p\ge7$, when $B_4$ is also a unit. Then
\[
 (e^z-1)Q(z)=z\pmod{z^{s+2}}
\]
over $\F_p$, using only factorials up to $s+1<p$. For $n=w+1,\ldots,2w+1$, multiply the coefficient of degree $n$ by $n!$. The polynomial
\[
 \sum_{i=0}^w [z^i]Q(z)\,Y(Y-1)\cdots(Y-i+1)
\]
vanishes at these $w+1$ distinct points but has constant term $1$, a contradiction. Set $i=s-h$. Then $N-i$ is a unit in both cases, $\binom{N-1}{i-1}$ is a unit, and Kummer gives $B_{N-i}/(N-i)\equiv B_h/h$, proving the claim.

Now suppose $0<u<s$ and $a=0$. Put $k=v_p(N-u)\ge1$. Since $j\equiv s\pmod{p-1}$ and $\binom Nj$ is a unit, its bottom digit is at most $u$ and digits $1,\ldots,k-1$ vanish. Hence $j\ge u+(s-u)p^k$ since the digit sum of $j$ is positive and congruent to $s$ modulo $p-1$. More explicitly, if its units digit is $v\le u$, then $j\ge v+(s-v)p^k$. Put $i=u+(s-u)p^{k-1}$. Then $2i<j$ since $u\le p-4$ and $(s-u)(p-2)p^{k-1}>u$. Subtraction of $i$ from $N$ uses exactly one borrow, also for $k=1$ when $i=s$. Thus $v_p\binom Ni=1$. As $N-i>0$ is divisible by $p-1$, we get $v_p(c_i)=0$.
\end{proof}

\subsection{Excluding the other roots}
For $b>0$ let $l$ be the first positive index of ordinate $a$, so $l<j/2$. For $b=0$ set $l=0$. The segment from $(l,a)$ to $(j,a-1)$ has no coefficient below it on its span. If $l>0$, the preceding slopes up to $l$ are at most $-1/l<-1/(j-l)$ by integrality of the ordinates and minimality of $l$.

For $a=0$ no lower ordinate occurs. For $a>0$ we detail the remainder of the polygon. Its vertices after $s=j$ on the descending part are
\[
 (sp^i,a-i-1)\quad(1\le i<a)
\]
and, if $\epsilon=1$, the first point of ordinate $-1$ at some abscissa $J_*\ge sp^a$. Indeed $v_p(c_t)\ge a-v_p(t)-1$ for $t>0$. For $0<t<sp^i$, $i<a$, either $v_p(t)<i$, or $t=kp^i$, $1\le k<s$, and $p-1\nmid N-t$. In either case $v_p(c_t)\ge a-i$. Equality at the displayed vertices with ordinate $a-i-1$ follows from $p-1\mid N-sp^i$ and Lucas applied to $\binom{N-1}{sp^i-1}$. An ordinate $-1$ requires $p^a\mid t$ and $t\equiv s\bmod(p-1)$, proving the bound on $J_*$. Thus each successive drop has height one and increasing horizontal length, the first after $s$ having length at least $s(p-1)$. This also proves that the proposed edge ending at $j$ lies on the polygon.

Each of these edges, including the one from $l$ to $j$, has left abscissa $z<N/2$ and right ordinate $\mu\le a$. For edges starting at or after $s$, use $z\le sp^{a-1}\le N/p$ since $N/p^a\equiv s\bmod(p-1)$. If the length is $e$, the roots have valuation $1/e$ and form one irreducible local factor $V$, since the ramification index of any root field is divisible by $e$. Write $B_N=VL_1$. For $V(x)=0$,
\[
 v_p(L_1(-x))=z/e+\mu,\qquad
 v_p(V(-x))=a+(N-1-z)/e-\mu.
\]
The first formula counts the $z$ larger valuations at $1/e$ each and sums the smaller ones using the polygon. The second uses the Bernoulli difference identity. Consequently
\[
 v_p(\Res(V,V^-))=e(a-\mu)+N-1-z\ge N/2.
\]
By \eqref{budget} none of these factors can be selected. For $b=0$ this finishes the proof. For $b>0$ the initial group ending at $l$ now satisfies Lemma~\ref{length}, giving $2v_p(F(0))\le b$ as claimed.

\subsection{Completion of the proof of Theorem~\ref{square}}
Let $S(M)=\prod_p p^{\lfloor v_p(M)/2\rfloor}$. The divisibility just proved and reflection give
\[
 \operatorname{lcm}(|F(0)|,|F(1)|)\mid S(M).
\]
No divisibility of the product of the two values is used.

\paragraph{Size of the constant term.}
We show that every root $z$ of $F$ satisfies $|z|>N/100$. Otherwise put $w=2\pi |z|$. The terms of $B_N(z)/B_N$ of degrees $2i\le N-2$ equal the cosine terms multiplied by $\zeta(N-2i)/\zeta(N)$. By $\zeta(s)-1\le3\cdot2^{-s}$ for $s\ge2$, the total difference from $\cos(2\pi z)$ is at most
\[
 3\cdot2^{-N}e^{2w}+2w^N/N!+w^N/(2N!)+\pi w^{N-1}/(2(N-1)!)<e^{-N/2}.
\]
Here the second term bounds the cosine tail, the last two bound the two leading terms, and the inequality follows from $j!\ge(j/e)^j$ and $N\ge200$. For instance, dividing the first term by $e^{-N/2}$ gives at most $3e^{-0.067N}$, and $2\pi eN/(100(N-1))<0.18$ controls the others. For a nearest odd quarter $u$ to $\Re z$, $|\cos(2\pi z)|\ge4|z-u|$ by the sine and hyperbolic sine bounds. Since $C\mid D$ is squarefree, $u$ cannot be a root of $F$. Hence
\[
 1\le4^d|F(u)|\le C(12N)^{d-1}e^{-N/2}<1,
\]
using $\log C+(d-1)\log(12N)\le J/2$. Thus $S(M)\ge |F(0)|> C(N/100)^d$. Applying this estimate to the reflected polynomial completes the proof.\hfill$\square$

\section{A refinement at quadratic initial edges}\label{filter}
Continue to write $c_i=\binom Ni B_{N-i}$. For $p\mid M_N$ let $b=v_p(M_N)$. Such a prime has $p\ge5$ and $p-1\nmid N$. Call $p$ eligible for the following test if $p\nmid N$ and $v_p(c_2)=0$.

\begin{prop}\label{split}
Under the assumptions of Theorem~\ref{square}, suppose $p$ is eligible. If $p\mid F(0)$, then $b=2h$ is even,
\begin{equation}\label{residue}
 -\frac{B_N}{p^{2h}c_2}\pmod p
 \quad\text{is a nonzero square},\qquad v_p(F(0))=h .
\end{equation}
The same holds at one.
\end{prop}
\begin{proof}
Here $a=0$. If $\epsilon=1$, the vertex $l$ in the proof of Theorem~\ref{square} equals two, and all later descending edges have already been excluded. If $\epsilon=0$, the initial group also ends at $(2,0)$ since $c_1=0$ and $c_2$ is a unit. Thus the only positive-valuation roots that can enter $F$ are the two of valuation $b/2$. Theorem~\ref{square} prevents taking both. Taking one requires a linear factor over $\Q_p$, so $b/2$ is an integer $h$ and equals $v_p(F(0))$. For this root $p^h y$, the unit $y$ solves
\[
 p^{-2h}B_N(p^hY)\equiv B_N/p^{2h}+c_2Y^2\pmod p .
\]
Indeed $c_3=0$ and for $i\ge4$ the scaled coefficient has valuation at least $(i-2)h-1\ge1$. Conversely, a nonzero square gives two simple local lifts by Hensel's lemma. This last assertion concerns local splitting only.
\end{proof}
Let $T_N$ be obtained from $S(M_N)$ by deleting the entire $p$-part at each eligible prime for which $b$ is odd or the square test fails. Then
\begin{equation}\label{filtered}
 \operatorname{lcm}(|F(0)|,|F(1)|)\mid T_N,\qquad
 C(N/100)^d<T_N\le S(M_N).
\end{equation}
One can thus use $T_N$ in place of $S(M_N)$ in Corollary~\ref{combined}.

\begin{prop}[Lifts of an irregular pair of order two]\label{lifts}
Let $(p,L)$ be an irregular pair of order two in the sense of Kellner \cite{Kellner}, so $0<L<p(p-1)$ is even, $p-1\nmid L$ and $p^2\mid M_L$. Suppose $p\nmid L$, $s=L\bmod(p-1)\ge6$, $v_p(\binom L2 B_{L-2})=0$ and $\Delta_{(p,L)}\ne0$, where
\[
 \Delta_{(p,L)}=p^{-2}\left(\frac{B_{L+p(p-1)}}{L+p(p-1)}-\frac{B_L}L\right)\bmod p.
\]
Of the $p$ indices $N_t=L+t p(p-1)$, $0\le t<p$, exactly one satisfies $p^3\mid M_{N_t}$. Among the other indices exactly $(p-1)/2$ pass the square test.
\end{prop}
\begin{proof}
Put $a_t=p^{-2}B_{N_t}/N_t$. The second-difference congruence in the proof of \cite[Proposition 2.7]{Kellner}, with order two and step $\varphi(p^2)$, gives $a_{t+2}-2a_{t+1}+a_t\equiv0\pmod p$. Thus $a_t\equiv a_0+t\Delta_{(p,L)}\pmod p$. Also $N_t\equiv L\pmod p$, and
\[
 \binom{N_t}2B_{N_t-2}
 =\frac{N_t(N_t-1)(N_t-2)}2\frac{B_{N_t-2}}{N_t-2}
\]
is constant modulo $p$ by Kummer since $s-2\ne0$. Hence the residues in \eqref{residue} with $h=1$ run through $\mathbb F_p$ once. Count zero and the nonzero squares.
\end{proof}
For example, $(37,284)$ gives eighteen square and eighteen nonsquare classes. The remaining index is $37580=284+28\cdot1332$, the lift recorded in \cite[Appendix]{Kellner}. The split count describes a local condition and gives no existence assertion for rational factors.

\section{Prime distribution for the degree bound}
We now prove Theorem~\ref{degree} independently of Theorem~\ref{square}. Replace the factor by its primitive representative $F$ with positive leading coefficient $C$. Write $P=\sqrt N$, $D_F=|\dd F|$, $\Delta=|\dd K|$, and let $A_K(p)$ count prime ideals of norm $p$. For a fixed nonnegative smooth function $w$ supported in a compact subinterval of $(1.02,1.08)$ with integral one, we shall prove, for $d<P$,
\begin{align}
 \sum_p w(p/P) A_K(p)\log p &\ge (0.7+o(1))dP-O_w(d^2\log N),\label{lo}\\
 \sum_p w(p/P) A_K(p)\log p &\le P+O_w(P^{1-\delta}d^2\log N).\label{hi}
\end{align}
Only \eqref{hi} needs the zero bound. The coefficient $0.7$ exceeds $1/2$, which is important for quadratic factors.
\subsection{The prime window}
Fix $w$ as above. For primes in its support write $N=q(p-1)+r$, $0\le r<p-1$, and put $y_p=\{N/(p-1)\}$. Then
\begin{equation}\label{window}
 \sum_{0.1<y_p<0.8}w(p/P)\log p=(0.7+o(1))P.
\end{equation}
The primes selected here divide the denominator of $B_N(X)-B_N$. Indeed, as shown below, $r<q<p$, so the two base-$p$ digits of $N$ are $q-1$ and $p-q+r$, with sum $p-1+r\ge p$. This is the digit criterion of Kellner and Sondow \cite{KS}. Bordellès, Luca, Moree and Shparlinski \cite{BLMS} obtained an asymptotic count of prime divisors of this denominator above $\sqrt N$. We need a weighted count with both a fixed window and a fractional-part restriction. We give the cancellation argument so the degree bound is independent of the stronger moving-window estimate in \cite{large}. By the prime number theorem and the weighted Weyl criterion it suffices to treat each fixed integer $h\ne0$. Put $f(x)=hN/(x-1)$, $\e(x)=e^{2\pi ix}$. We prove $\sum_{p\in I}\e(f(p))\log p=o(P)$ uniformly in subintervals $I$ of $(1.02P,1.08P)$. Partial summation then inserts $w$. Trigonometric majorants and minorants of the interval indicator, with arbitrarily small integral excess, justify the criterion.

Replace primes by the von Mangoldt weight at cost $O(\sqrt P\log^2 P)$. With $U=V=\lfloor P^{1/6}\rfloor$, use Dirichlet convolution
\[
 \Lambda=\Lambda_{\le V}+\mu_{\le U}*\log
 -\mu_{\le U}*\mathbf1*\Lambda_{\le V}
 +(\mu_{>U}*\mathbf1)*\Lambda_{>V}.
\]
This follows from $\log=\mathbf1*\Lambda$ and $\mu*\mathbf1$ being the identity. The first term vanishes on $I$. We use the classical second derivative estimate \cite{GK}: for $Y$ consecutive terms with $\lambda\le |g''|\le C\lambda$ on their span, the sum of $\e(g)$ is $O_C(Y\sqrt\lambda+\lambda^{-1/2})$.

For the middle terms the outer index is $m\le UV$, with coefficient bounded by $1+\log m$. The inner sum over $mn\in I$ has second derivative of size $\asymp_h m^2/P$. Thus its unweighted sum on any subinterval is $O_h(\sqrt P+\sqrt P/m)$. Partial summation for the possible $\log n$ costs $O(\log P)$. The total is $O_h(P^{5/6}\log^3 P)$.

Split the last term dyadically into $m\asymp L$, $n\asymp K_0$, interchanging variables so $L\ge K_0\gg P^{1/6}$ and $LK_0\asymp P$. Both coefficient sequences are $O_\eps(P^\eps)$ by the divisor bound. Write $T$ for the bilinear sum. Cauchy's inequality in $m$, then van der Corput differencing in $n$ with $R=\lfloor P^{1/8}\rfloor$, give
\[
 |T|^2\ll_\eps P^\eps\left(\frac{P^2}R+
 \frac{LK_0}R\sum_{j=1}^R\sum_{n\asymp K_0}
 \left|\sum_{m\in I_{n,j}}\e(f(m(n+j))-f(mn))\right|\right).
\]
Here $I_{n,j}$ imposes both product conditions and the dyadic restrictions. Sum correlations over $m$ before taking absolute values: the shifted $n$-coefficients are independent of $m$. Cauchy costs $O_\eps(LP^\eps)$ and differencing costs $O(K_0/R)$ per shift. Arbitrarily small powers are absorbed into $\eps$.

The derivative in $v$ of $v^2f''(mv)$ equals $v(2f''(mv)+mvf'''(mv))$. Since
\[
 2f''(x)+xf'''(x)=-2hN(x+2)/(x-1)^4,
\]
this has fixed sign and magnitude $\asymp_h 1/L$ from $n$ to $n+j$. Thus the second derivative of the inner phase in $m$ has size $\asymp_h j/L$. The sum is $O_h(\sqrt{Lj}+\sqrt{L/j})$. Consequently
\[
 |T|^2\ll_{h,\eps} P^{2+\eps}
 \left(R^{-1}+\sqrt{R/L}+(LR)^{-1/2}\right)
 \ll_{h,\eps}P^{2-1/8+\eps}.
\]
Here $L\gg P^{1/2}$, so $\sqrt{R/L}\ll P^{-3/16}$. Taking square roots and summing over $O(\log^2 P)$ rectangles gives $O_{h,\eps}(P^{15/16+\eps})$. Hence the weighted fractional parts are equidistributed. The interval has length $0.8-0.1=0.7$ and $\int w=1$, which proves \eqref{window}.

\subsection{Local splitting of the reduction}
For $p$ counted in \eqref{window} write $x=(p-1)/P$. For large $P$ we have $1<x<1.08$, $q=\lfloor P/x\rfloor<p$ and $r=y_pxP$. The inequalities
\[
 0.8(1.08)^2<1,\qquad
 q-r\ge P(1/1.08-0.8\cdot1.08)-1
\]
give $4\le r<q$ and $N-pr=(q-r)(p-1)>P$ for large $P$.

By von Staudt--Clausen all coefficients of $B_N$ have $p$-valuation at least $-1$. The multiplication formula gives
\[
 pB_N(X)\equiv\sum_{i=0}^{p-1}(X+i)^N
 \equiv-\binom{q-1}{r}(X^p-X)^r\pmod p.
\]
For the first step expand $p^N\sum_i B_N((X+i)/p)$ and use $p^j B_j\equiv0\bmod p$ for $j\ge1$ at these odd primes. For the second put $z=X+i$, $Y=X^p-X$. In characteristic $p$ write $z^N=z^{p-q+r}(z+Y)^{q-1}$. The exponents of $z$ range from $p-q+r$ to $p+r-1<2(p-1)$. Only exponent $p-1$ survives summation: for larger exponents $j$, $\binom j{p-1}$ vanishes modulo $p$. Its contribution is the displayed term, whose scalar is a unit.

The last Newton side of $pB_N$ runs from $(pr,0)$ to $(N,1)$. The $N-pr$ roots of negative valuation belong to one irreducible local factor since each has valuation $-1/(N-pr)$, whose denominator divides the local degree. If $d<P$ none can occur in $F$. Its monic normalization lies in $\Z_p[X]$, so its leading coefficient $C>0$ before normalization is a unit by primitivity. Monic division into $pB_N$ gives integral quotient. Hence $\bar F$ splits over $\F_p$, possibly with repetitions.

Finally $d=1$ is impossible. At $p=3$ the reduction of $3B_N$ is $\sum_{i=0}^2(X+i)^N$, nonzero at every residue since its value is $2$. A negative valuation cannot give a rational root either: the last Newton side has height one and even length, since a coefficient of valuation $-1$ requires positive even Bernoulli index.

\section{Proof of the degree bound}\subsection{Discriminants and prime ideals}
Write $F(X)=CX^d+f_1X^{d-1}+\cdots+f_d$ with $C>0$. Recall the discriminants $D_F$ and $\Delta$. We prove
\begin{equation}\label{disc}
 \Delta\mid D_F,\qquad \log D_F\ll d^2\log N.
\end{equation}
The least common denominator of $B_N(X)$ is squarefree, by von Staudt--Clausen. Clearing it gives a primitive polynomial, so Gauss' lemma shows that $C$ is squarefree. For each prime $\ell\mid C$ the monic normalization of $F$ has a nonintegral root at $\ell$ by primitivity. The final height-one side of $B_N$ has length $j$ with $\ell-1\mid j$ since the left endpoint uses $\binom Nj B_j$ of valuation $-1$ (index $1$ has integral coefficient). Thus $\ell-1\le j\le d$, giving $C\le(d+1)!$.
The classical even Bernoulli value formula gives $|B_j|\le j!$. For $|z|>2N$ the lower terms of $B_N(z)/z^N$ have total absolute value below $\sum_{j\ge1}2^{-j}=1$. Hence
\[
 1\le D_F\le C^{2d-2}(4N)^{d(d-1)}.
\]

To check the field bound without assuming monicity, take the lattice generated by $1$ and
\[
 u_j=C\alpha^j+f_1\alpha^{j-1}+\cdots+f_{j-1}\alpha
 =-f_j-f_{j+1}/\alpha-\cdots-f_d/\alpha^{d-j}
 \quad(1\le j<d).
\]
At each finite place one expression is integral according as $|\alpha|_v\le1$ or $|\alpha|_v>1$. These are algebraic integers. The basis change from the power basis has determinant $C^{d-1}$, so the absolute lattice discriminant is $C^{2d-2}\prod_{i<j}|\alpha_i-\alpha_j|^2=D_F$. This equals $\Delta$ times the square of the lattice index in the ring of integers. No ring closure of the lattice is needed.

\paragraph{Local loss.}
At a selected $p$ let the multiplicities of the distinct roots be $m_i$. Since $p>d$, the Sylvester matrix of $F,F'$ has nullity $\sum_i(m_i-1)$ modulo $p$, the degree of the gcd. Its determinant is $\pm C\dd F$. Smith normal form and $p\nmid C$ give
\[
 \sum_{m_i\ge2}m_i\le2\sum_i(m_i-1)\le2v_p(D_F).
\]
Each remaining simple root lifts by Hensel to a distinct root in $\Q_p$. These give distinct linear factors of $F$ over $\Q_p$. By
$K\otimes\Q_p\simeq\Q_p[X]/(F)\simeq\prod_{\pp\mid p}K_{\pp}$
each such factor gives a separate completion $\Q_p$, hence a prime ideal of norm $p$. We used no assumption about the index of a power order. Thus $A_K(p)\ge d-2v_p(D_F)$. Summing with \eqref{window} proves \eqref{lo}, since $\sum_p v_p(D_F)\log p=\log D_F$.

\subsection{Uniform analytic bound and conclusion}
Write $\mathcal M(s)=\int_0^\infty w(u)u^{s-1}\,du$. Apply \cite[Theorem 10]{BV} to $g(t)=w(e^t/P)$, compactly supported in $t>0$. In that convention $\widehat g(-is)=P^s \mathcal M(s)$. The exact identity is
\[
 \sum_{\pp}\sum_{k\ge1}\log(\Nm\pp)\, w((\Nm\pp)^k/P)
 =P-\sum_\rho P^\rho \mathcal M(\rho).
\]
All zeros are counted with multiplicity. By positivity the left side dominates the sum in \eqref{hi}. The trivial zeros contribute $O_w(d)$ since the multiplicity at each nonpositive integer is at most $d$ and $|\mathcal M(-j)|\ll_w 1.02^{-j}$.

For clarity, put $\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)$ and $\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)$. For signature $(r_1,r_2)$ the completed entire function of order one
\[
 \xi(s)=s(s-1)\Delta^{s/2}\Gamma_{\mathbb R}(s)^{r_1}
 \Gamma_{\mathbb C}(s)^{r_2}\zeta_K(s)
\]
satisfies $\xi(s)=\xi(1-s)$. Subtract its Hadamard logarithmic derivatives at $2$ and $-1$. The constant terms cancel, giving an absolutely convergent sum over the nontrivial zeros
\[
 2\xi'(2)/\xi(2)=\sum_\rho^*
 \left((2-\rho)^{-1}+(1+\rho)^{-1}\right).
\]
Each real part is at least $1/(2(1+(\Im\rho)^2))$. The gamma contributions are $O(d)$ and $|\zeta_K'/\zeta_K(2)|\le d|\zeta'/\zeta(2)|$ by Euler products. Thus $\sum_\rho^*(1+(\Im\rho)^2)^{-1}\ll\log\Delta+d$. Two integrations by parts in $\log u$ give $|\mathcal M(\sigma+i\tau)|\ll_w(1+\tau^2)^{-1}$ uniformly for $0\le\sigma\le1$. Now, and only now, $H_\delta(K)$ supplies $|P^\rho|\le P^{1-\delta}$ for the nontrivial zeros. This proves \eqref{hi} by \eqref{disc}.

\paragraph{Comparison.} For $d\ge P$ the theorem is immediate. Otherwise $d\ge2$ and for large $P$, $0.7+o(1)\ge0.65$. Thus \eqref{lo}--\eqref{hi} give
\[
 0.15dP\le(0.65d-1)P\ll P^{1-\delta}d^2\log N.
\]
Division gives Theorem~\ref{degree}. The $o(1)$ depends on the fixed weight and the prime window only.

\section{The size of the obstruction}
\begin{proof}[Proof of Corollary~\ref{combined}, with $T_N$]
Choose the irreducible factor of \eqref{upper} and its primitive integral representative. As shown above, $C\le(d+1)!$. Hence
\[
 J\ll d^2\log N\ll N\frac{(\log\log N)^2}{\log N}=o(N).
\]
Thus \eqref{size} holds for all sufficiently large $N$. Combining \eqref{filtered} with Theorem~\ref{degree} gives
\[
 \log S(M_N)\ge\log T_N>d\log(N/100)\gg_\delta N^{\delta/2}.
\]
\end{proof}
More generally, under the upper-degree input alone, let $h$ be the degree of the entire cofactor of the largest irreducible factor, assuming as in \cite[Theorem 1]{large} that $h\ll\sqrt N\log\log N/\log N$. If $h>0$, the same estimate for $J$ applies directly to the cofactor and yields
\[
 h<\frac{\log T_N}{\log(N/100)} .
\]
In particular, squarefreeness of $M_N$ would suffice at such an index. This implication does not require any zero estimate.

\paragraph{Computations.}
The supplementary scripts check the Newton polygon and the local test using exact arithmetic. Among even $4\le N\le10000$ and primes $5\le p\le10001$ there are seventeen pairs with $p^2\mid M_N$. All have $b=2$ and are eligible. Nine pass the square test. These counts exclude primes above the search limit and do not determine $S(M_N)$ or $T_N$. The proofs do not depend on the computations.

\begin{center}\small
\begin{tabular}{rrrrc}
\toprule
$N$ & $p$ & $c_2\bmod p$ & $-B_N/(p^2c_2)\bmod p$ & Square?\\
\midrule
228&103&47&1&yes\\
284&37&16&3&yes\\
914&59&9&36&yes\\
1434&271&71&86&no\\
1616&37&16&28&yes\\
2948&37&16&16&yes\\
3292&67&10&53&no\\
4280&37&16&4&yes\\
4336&59&9&44&no\\
5612&37&16&29&no\\
5768&101&61&84&yes\\
6302&157&82&125&no\\
6944&37&16&17&no\\
7714&67&10&14&yes\\
7758&59&9&52&no\\
8276&37&16&5&no\\
9608&37&16&30&yes\\
\bottomrule
\end{tabular}
\end{center}
For each row the associated irregular pair of order two is $(p,L)$ with $L$ the least positive residue of $N$ modulo $p(p-1)$. Different rows can belong to the same branch.

\paragraph{Scope.}
An upper estimate $\log T_N=o(N^{1/4})$ at all even indices would, together with the two inputs of Corollary~\ref{combined} for $\delta=1/2$, imply eventual irreducibility. The single-prime count in Proposition~\ref{lifts} does not control simultaneous contributions at a fixed index.

\paragraph{AI assistance.}
OpenAI's ChatGPT contributed substantially to the arguments, exposition, literature search and computational checks. This manuscript has not been formally verified.

\end{document}